\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{pdfauthor={Kunal Tyagi},
colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={Universal noise couplings for flow matching},
pdfsubject={Flow matching, optimal transport and information theory}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\KL}{D_{\rm KL}}
\newcommand{\TV}{d_{\rm TV}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\dd}{\mathop{\rm d}\nolimits}

\newcommand{\Var}{\operatorname{Var}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\calL}{\mathcal L}
\newcommand{\calI}{\mathcal I}
\newcommand{\N}{\mathcal N}
\newcommand{\op}{\mathrm{op}}

\begin{document}
\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries Universal noise couplings for flow matching\par}
\vspace{.55em}
{\large How a vanishing error can double the information rate\par}
\vspace{.75em}
{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par
\vspace{.25em}
{\small 1 January 2027}
\end{center}
\vspace{.3em}
\begin{abstract}
Can a training procedure use the observed data to manufacture an easier noise assignment while preserving the prescribed noise law for every data distribution? We allow an arbitrary randomized kernel on $N$ observations. At a standard Gaussian design point in dimension $d$, with $(\log N)/d\to R$, the minimum integrated squared velocity error per coordinate under exact marginal validity tends to $H(R)=e^{-R}\arcsin(e^{-R})$. A tolerance of $1/d$ in total variation reduces this to $H(2R)$, even for every fixed set of polynomially many output rows. Requiring the same tolerance jointly on the full batch restores $H(R)$. A contamination argument and two tests also identify the optimum for a range of joint accuracy and inspection exponents. At batch rate one and combined exponent $0.2$ it is $H(1.8)$. On an even alphabet of size $M$ at uniform data with $N=o(M)$ and vanishing tolerance $\delta$, near-perfect copying under inspection of any $\ell$ rows is possible precisely when $N\delta^2/(\ell\sqrt M)$ diverges. For a Gaussian family a rotation on the sample axis minimizes quadratic transport cost at every covariance. With unknown location one aligns only the contrasts. We bound the excess cost by a weighted spectral tail, measure it against optimal permutations, and give a case where using it outside this family produces maximal batch error.
\end{abstract}

\section{Introduction}
In flow matching one regresses a velocity from a point on a path between a noise sample and a data sample \cite{lipman}. The joint law of those two samples is a design choice. A common way to exploit it is to draw two lists independently and pair them by a permutation \cite{pool,tong}. Every noise sample is then used exactly once. The training loss, however, often examines just one pair at a time. What does it cost to preserve the entire list?

This question has a statistical complication. If one knew that data and noise were both standard normal, one could take the same point twice and incur zero loss. We require the noise generator to work under \emph{every} iid data law without access to additional data. We evaluate the cost of this requirement at one particularly favorable law. This separates what can be learned from a batch from what is already known about the reference distribution.

There are two distinct effects. First, even a small allowable error changes which couplings can be used. Exact validity makes the noise independent of the empirical measure, whereas approximate validity allows the algorithm to test whether a candidate channel is safe. Second, the number of outputs that must look jointly correct determines whether a small contamination can expose a failure. We show how both effects survive optimization over nonlinear predictors. We then change the family of laws itself, obtaining a constructive example where a linear number of rows per dimension suffices for a fixed small loss. All results concern training couplings. Generation quality is a separate question.

The doubled rate uses an exponentially large batch when $R>0$. Its test is calibrated to a standard Gaussian design and uses a quadratic number of pair terms on the reserved sample. The noise guarantee holds for all input laws. The velocity bound concerns the design only. Section~\ref{sec:joint} treats simultaneous changes in the inspection size and tolerance. Section~\ref{sec:common} distinguishes optimizing over a common law for the entire path from optimizing separately at each time. Sections~\ref{sec:polar} and~\ref{sec:emp} change the question to transport under a Gaussian family assumption and an empirical comparison using linear velocity predictors. With centered Gaussian data the polar rule needs no fallback, adapts to every positive definite covariance, and uses $O(Nd^2)$ dense arithmetic when $N\ge d$. No trained generator is evaluated.

\section{What does it mean to preserve the noise law?}
Let $Y^N$ be an iid batch from an unknown probability $P$ on $\mathbb R^d$. A stochastic kernel observes the entire batch and produces $X^N$ with private randomness. There is no prior training data or parameter depending on $P$. A reference law $\mu$ is fixed. We ask for one of two guarantees, for \emph{every} $P$.
\begin{enumerate}
\item \textbf{Batch validity.} The law of $X^N$ has total variation distance at most $\delta$ from $\mu^{\otimes N}$.
\item \textbf{Row validity.} With $J$ uniform on $[N]$ independent of everything, the law of $X_J$ has total variation distance at most $\delta$ from $\mu$.
\end{enumerate}
The second definition can equivalently require the bound separately for every index for purposes of optimizing average loss. Uniformly permute the input rows and undo the permutation on the output. This preserves the average pair law and equalizes the marginals. Outputs in the row model may be dependent.

Write $Q_P$ for the law of $(X_J,Y_J)=(X,Y)$. Define $Z_t=(1-t)X+tY$ and $V=Y-X$, and measure
\[
    L_t(Q)=\inf_m d^{-1}\E_Q\|V-m(Z_t)\|^2,\qquad
    L(Q)=\int_0^1L_t(Q)\,dt .
\]
The predictor may use the whole interpolated vector and the time. It gets no information about other rows. One kernel is used for all $t$. The loss averages over training batches. We evaluate performance at $P=\mu=\N(0,I_d)$ subject to the universal validity constraint, including at other distributions. A procedure may favor this design point. The constraint on validity is uniform, while our optimality statement for risk is pointwise.

We use $\TV(P,Q)=\sup_A|P(A)-Q(A)|$, relative entropy $\KL(P\|Q)$, and mutual information $\calI(X;Y)$, the relative entropy of a joint law to the product of its marginals. All logarithms are natural. Put
\[
  u(r)=\sqrt{1-e^{-2r}},\qquad
  H(r)=e^{-r}\arcsin(e^{-r}),\qquad
  B_t(r)=\frac{e^{-2r}}{(1-t)^2+t^2+2t(1-t)u(r)} .
\]
Direct integration gives $\int_0^1B_t(r)\,dt=H(r)$ by substituting $z=t/(1-t)$.

\begin{theorem}[Two information rates]\label{thm:main}
Let $d\to\infty$ with $(\log N)/d\to R\in(0,\infty)$. At the Gaussian design point the following are the limits of the infimum of $L$ over the indicated kernels.
\begin{center}
\begin{tabular}{lll}
\toprule
Uniform requirement & Tolerance & Limiting optimum\\
\midrule
Batch & $\delta_d\to\delta<1$ & $(1-\delta)H(R)$\\
Row & $\delta_d=0$ & $H(R)$\\
Row & $\delta_d>0,\ \log(1/\delta_d)=o(d),\ \delta_d\to\delta<1$
    & $(1-\delta)H(2R)$\\
\bottomrule
\end{tabular}
\end{center}
Here $0\le\delta_d\le1$. For each fixed $t$ the limit of the corresponding pointwise infimum is given by the same table with $H$ replaced by $B_t$. The upper bounds at positive limiting tolerance allow an exceptional fraction of batches with arbitrary noise.
\end{theorem}

In particular, if $\delta_d=1/d$, then full-batch validity has the same limiting optimum as exact validity. Row validity with that error tolerance has the same limiting optimum as exact permutations with the \emph{square} of the batch size. This is a statement about a population loss. It does not count computational work or prove a reduction in generation error. Exact row validity and vanishing row error lead to different answers.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=8.4cm,y=2.35cm,font=\footnotesize]
\foreach \v in {0,0.4,0.8,1.2,1.6}{
  \draw[gray!22] (0,\v)--(1.2,\v);
  \node[left,text=graytext] at (0,\v) {\v};
}
\foreach \i in {0,0.2,0.4,0.6,0.8,1.0,1.2} {
  \node[below,text=graytext] at (\i,0) {\i};
}
\draw[navy,very thick] plot coordinates {(0,1.570796) (0.01,1.415386) (0.02,1.344306) (0.03,1.287849) (0.04,1.239260) (0.05,1.195883) (0.06,1.156336) (0.07,1.119787) (0.08,1.085684) (0.09,1.053641) (0.1,1.023369) (0.11,0.994649) (0.12,0.967307) (0.13,0.941202) (0.14,0.916219) (0.15,0.892260) (0.16,0.869245) (0.17,0.847101) (0.18,0.825768) (0.19,0.805192) (0.2,0.785324) (0.21,0.766123) (0.22,0.747550) (0.23,0.729572) (0.24,0.712156) (0.25,0.695276) (0.26,0.678904) (0.27,0.663017) (0.28,0.647593) (0.29,0.632612) (0.3,0.618056) (0.31,0.603905) (0.32,0.590144) (0.33,0.576758) (0.34,0.563733) (0.35,0.551054) (0.36,0.538710) (0.37,0.526688) (0.38,0.514976) (0.39,0.503565) (0.4,0.492444) (0.41,0.481603) (0.42,0.471033) (0.43,0.460726) (0.44,0.450673) (0.45,0.440866) (0.46,0.431298) (0.47,0.421961) (0.48,0.412848) (0.49,0.403953) (0.5,00.39527070) (0.51,0.386792) (0.52,0.378513) (0.53,0.370428) (0.54,0.362531) (0.55,0.354818) (0.56,0.347283) (0.57,0.339920) (0.58,0.332727) (0.59,0.325697) (0.6,0.318828) (0.61,0.312113) (0.62,0.305551) (0.63,0.299135) (0.64,0.292864) (0.65,0.286732) (0.66,0.280738) (0.67,0.274876) (0.68,0.269144) (0.69,0.263538) (0.7,0.258056) (0.71,0.252694) (0.72,0.247449) (0.73,0.242319) (0.74,0.237301) (0.75,0.232392) (0.76,0.227589) (0.77,0.222891) (0.78,0.218293) (0.79,0.213795) (0.8,0.209394) (0.81,0.205087) (0.82,0.200872) (0.83,0.196747) (0.84,0.192711) (0.85,0.188760) (0.86,0.184893) (0.87,0.181109) (0.88,0.177404) (0.89,0.173778) (0.9,0.170229) (0.91,0.166755) (0.92,0.163354) (0.93,0.160024) (0.94,0.156764) (0.95,0.153573) (0.96,0.150448) (0.97,0.147389) (0.98,0.144394) (0.99,0.141462) (1,0.138590) (1.01,0.135779) (1.02,0.133026) (1.03,0.130330) (1.04,0.127690) (1.05,0.125104) (1.06,0.122573) (1.07,0.120093) (1.08,0.117665) (1.09,0.115288) (1.1,0.112959) (1.11,0.110678) (1.12,0.108444) (1.13,0.106256) (1.14,0.104113) (1.15,0.102015) (1.16,0.099959) (1.17,0.097945) (1.18,0.095973) (1.19,0.094041) (1.2,0.092149)};
\draw[pine,very thick,dashed] plot coordinates {(0,1.570796) (0.01,1.344306) (0.02,1.239260) (0.03,1.156336) (0.04,1.085684) (0.05,1.023369) (0.06,0.967307) (0.07,0.916219) (0.08,0.869245) (0.09,0.825768) (0.1,0.785324) (0.11,0.747550) (0.12,0.712156) (0.13,0.678904) (0.14,0.647593) (0.15,0.618056) (0.16,0.590144) (0.17,0.563733) (0.18,0.538710) (0.19,0.514976) (0.2,0.492444) (0.21,0.471033) (0.22,0.450673) (0.23,0.431298) (0.24,0.412848) (0.25,00.39527070) (0.26,0.378513) (0.27,0.362531) (0.28,0.347283) (0.29,0.332727) (0.3,0.318828) (0.31,0.305551) (0.32,0.292864) (0.33,0.280738) (0.34,0.269144) (0.35,0.258056) (0.36,0.247449) (0.37,0.237301) (0.38,0.227589) (0.39,0.218293) (0.4,0.209394) (0.41,0.200872) (0.42,0.192711) (0.43,0.184893) (0.44,0.177404) (0.45,0.170229) (0.46,0.163354) (0.47,0.156764) (0.48,0.150448) (0.49,0.144394) (0.5,0.138590) (0.51,0.133026) (0.52,0.127690) (0.53,0.122573) (0.54,0.117665) (0.55,0.112959) (0.56,0.108444) (0.57,0.104113) (0.58,0.099959) (0.59,0.095973) (0.6,0.092149) (0.61,0.088479) (0.62,0.084958) (0.63,0.081580) (0.64,0.078337) (0.65,0.075225) (0.66,0.072238) (0.67,0.069372) (0.68,0.066620) (0.69,0.063979) (0.7,0.061444) (0.71,0.059010) (0.72,0.056674) (0.73,0.054431) (0.74,0.052277) (0.75,0.050210) (0.76,0.048225) (0.77,0.046319) (0.78,0.044489) (0.79,0.042732) (0.8,0.041044) (0.81,0.039424) (0.82,0.037868) (0.83,0.036374) (0.84,0.034940) (0.85,0.033562) (0.86,0.032239) (0.87,0.030968) (0.88,0.029747) (0.89,0.028575) (0.9,0.027450) (0.91,0.026369) (0.92,0.025330) (0.93,0.024333) (0.94,0.023375) (0.95,0.022455) (0.96,0.021571) (0.97,0.020723) (0.98,0.019907) (0.99,0.019124) (1,0.018372) (1.01,0.017649) (1.02,0.016955) (1.03,0.016289) (1.04,0.015648) (1.05,0.015033) (1.06,0.014442) (1.07,0.013875) (1.08,0.013330) (1.09,0.012806) (1.1,0.012303) (1.11,0.011819) (1.12,0.011355) (1.13,0.010909) (1.14,0.010480) (1.15,0.010069) (1.16,0.009673) (1.17,0.009293) (1.18,0.008928) (1.19,0.008578) (1.2,0.008241)};
\node[rotate=90,text=graytext] at (-.117,.8) {Integrated risk};
\node[text=graytext] at (.6,-.32) {Batch rate $R$ in nats per coordinate};
\node[anchor=west,text=navy] at (.50,1.32) {Exact row or vanishing batch error};
\draw[navy,very thick] (.42,1.32)--(.49,1.32);
\node[anchor=west,text=pine] at (.50,1.06) {Row error $1/d$};
\draw[pine,very thick,dashed] (.42,1.06)--(.49,1.06);
\draw[graytext,thin,densely dotted] (.25,0)--(.25,0.395270)--(.5,0.395270)--(.5,0);
\fill[pine] (.25,0.395270) circle (1.9pt);
\fill[navy] (.5,0.395270) circle (1.9pt);
\end{tikzpicture}
\caption{Limiting population optima from Theorem~\ref{thm:main}. The marked points have equal risk. Changing which outputs must jointly have the right law can halve the logarithmic batch size needed for a given risk.}
\label{fig:rates}
\end{figure}

\section{Exact validity and the role of permutations}
A kernel is free to synthesize new noise vectors. Exact validity for every data law severely restricts the extra freedom this might seem to give.

\begin{theorem}[Representation under exact validity]\label{thm:repr}
Under exact batch validity, for every $P$ the law of a uniformly chosen pair can be realized by drawing $X^N$ and $Y^N$ independently from $\mu^{\otimes N},P^{\otimes N}$ and assigning them by a random permutation depending on both lists. The permutation rule can be chosen simultaneously for all $P$.

Under exact row validity, conditional on the unordered multiset of $Y^N$, $X_J$ has law $\mu$. Consequently $Q_P\le N(\mu\otimes P)$ as measures. Under exact batch validity the stronger entropy bound $\calI_{Q_P}(X;Y)\le\log(N!)/N$ holds.
\end{theorem}
\begin{proof}
Let $T$ denote the empirical multiset, including repetitions. For a measurable output event, average its conditional probability over the input permutations and subtract the required probability, using the relevant output ($X^N$ or $X_J$). This defines a symmetric bounded function $f$ of $N$ points. By hypothesis $\int f\,dP^{\otimes N}=0$ for every $P$. For any fixed $y_1,\ldots,y_N$ substitute $P=\sum_j p_j\delta_{y_j}$. The integral is a homogeneous polynomial of degree $N$ vanishing on the probability simplex, hence zero on the positive orthant. Its coefficient of $\prod_j p_j$ is $N! f(y_1,\ldots,y_N)$, also when the points are repeated. Therefore the conditional output law, averaged over input permutations, is exactly the specified law on every multiset. This is completeness of the empirical multiset and the elementary mechanism behind Basu's theorem \cite{fraser,basu,lehmann,nogales}.

In the batch case take the original conditional experiment given $T$, with the data in a uniform random order. Its $X$-batch marginal is the fixed product law. Disintegrate to obtain the conditional distribution of that data ordering given $T,X^N$. This kernel depends only on the original rule. For clarity one can sort each multiset lexicographically, take the finitely many conditional noise laws for the possible permutations, and weight the permutations by their Radon--Nikodym derivatives relative to their uniform mixture. Jointly measurable versions exist on standard Borel spaces. Given the independently drawn lists, use this posterior to assign the data to the noise entries. This reproduces the desired paired list in noise order, and therefore the law of a uniform pair. For the converse, apply any assignment to the independent lists after randomly relabeling the iid data, return noise in the order of the paired data and undo the relabeling. The random output order is then uniform independently of the paired list, and the multiset of noise is unchanged.

In the row case the conditional marginal statement also follows from the polynomial identity. For any measurable event $E$ of pairs, the conditional probability of a hit is bounded by $\sum_i\int\ind_E(x,y_i)\mu(dx)$. Average over $T$. For the batch entropy inequality, each event for the ordered list of pairs is bounded by the sum of its probabilities over all $N!$ fixed permutations under the independent product. Hence its relative entropy to the pair product law is at most $\log(N!)$. The chain rule and convexity show that $N$ times the relative entropy of the average row law is no larger.
\end{proof}

\begin{remark}[Single-row information]
The exact row condition in fact implies $\calI(X;Y)\le\log N-1+1/N$. Conditional on $X=x$ the unordered data have their original iid multiset law. The paired datum is selected from this list. For any bounded measurable $f$, its expected score is at most $\E\max_i f(Y_i)$. Writing $g$ for the quantile of $f(Y_1)$, this last quantity is $\int_0^1g(v)Nv^{N-1}\,dv$. Subtracting $\log\int_0^1e^{g(v)}\,dv$ gives at most the relative entropy of the density $Nv^{N-1}$ to uniform, namely $\log N-1+1/N$. The variational formula for relative entropy and averaging in $x$ prove the claim. This is the familiar best-of-$N$ divergence calculation \cite{hilton,beirami}. Its role here is to bound even a sampler that does not explicitly rerank observations.
\end{remark}

\section{What survives approximation?}\label{sec:tag}
Completeness is an exact statement about a polynomial. The usual polarization bounds for recovering its coefficients from small values on the simplex deteriorate exponentially with $N$ \cite{janson}. We use repeated draws from a random discrete alternative instead, following a device used by Hore and Barber \cite[Appendix A.1]{hore}. The scale is set by the probability that two draws select the same atom.

\begin{lemma}[Testing with random atoms]\label{lem:tag}
Fix any data law $P$, any pair event $E$, and an integer $m\ge1$. Under row validity with tolerance $\delta$,
\begin{equation}\label{eq:row}
     Q_P(E)\le\delta+m(\mu\otimes P)(E)+\binom N2/m.
\end{equation}
Under batch validity, let $0<k\le N$, $\eta>0$, and let $D$ be any set of atypical noise vectors. Then
\begin{equation}\label{eq:batch}
 Q_P\{(X,Y)\in E\ \text{or}\ X\in D\}
 \le \delta+Nm(\mu\otimes P)(E)+\mu(D)/\eta+\eta
             +(1-k/N)^N+\frac{k^2}{2m}.
\end{equation}
\end{lemma}

\begin{proof}
Draw $m$ independent reference points $U_j\sim P$. For row validity, condition on this list and apply the kernel with data drawn from its empirical law. Every data row is a reference point. Thus a hit of $E$ implies that the output row belongs to $\bigcup_j\{x:(x,U_j)\in E\}$. By row validity the conditional probability of this event is at most $\delta$ plus its $\mu$ probability. Average and use the union bound. Except with probability $\binom N2/m$ the indices of the $N$ reference points are all different. Given distinct indices and averaged over $U$, the input batch has exactly its original iid law. This proves \eqref{eq:row}.

For batch validity apply the kernel to iid observations, conditional on the reference points, from
\[
           (1-k/N)P+\frac{k}{Nm}\sum_{j=1}^m\delta_{U_j}.
\]
Mark rows drawn from the discrete component. The probability of no mark is $(1-k/N)^N$ and a union bound gives at most $k^2/(2m)$ for any repeated marked index. On the complement, conditional on any fixed pattern of marks and distinct indices and averaged over their values, the input has iid law $P$. A uniformly chosen marked row is uniform on the batch by symmetry of the mark pattern and independent of the input values after this averaging. The kernel has no access to marks. Thus its pair has law $Q_P$.

Test the entire output batch for either of the following events. Some output row forms an $E$ pair with some reference point, or the fraction of its rows lying in $D$ exceeds $\eta$. Under independent reference noise the first event has average probability at most $Nm(\mu\otimes P)(E)$, and the second at most $\mu(D)/\eta$ by Markov. Apply the batch TV allowance \emph{once} to their union for each fixed reference list. If the marked row hits $E$ the first test succeeds. If the atypical fraction is at most $\eta$, the probability of the marked row being atypical, including this restriction, is at most $\eta$ by the same unconditional symmetry given successful marking. Adding the failed-mark probabilities proves \eqref{eq:batch}.
\end{proof}

For batch validity we used few marks so that $m$ could be small. Looking at all output rows costs a factor $N$ in the first test. Under row validity one must test a single row. Taking all rows from the empirical law instead costs order $N^2$ reference points. This difference in exponents is attained below.

\begin{remark}[Smooth alternatives suffice]
At the Gaussian design point the converses hold even if validity is required only for smooth strictly positive densities. At fixed $N$ the guarantee extends by convolution with narrow Gaussian kernels to all densities, using continuity of product laws and contraction under a kernel in TV. In the random-atom arguments, partition data space into finitely many cells. Replace each reference atom by the data law conditional on its cell, drawing the cell label with its population mass. Distinct reference indices still give iid observations after averaging, even when the labels can coincide. For events constant in the data argument within each cell, the same section tests apply. For exact validity the polynomial proof applied to mixtures of the cell laws shows independence of the output and the unordered cell labels, giving the same $N$-fold domination on such events. Every finite union of measurable rectangles is covered by some partition. Approximation in the finite measure $Q_P+\mu\otimes P$ extends the inequalities to arbitrary events.
\end{remark}

\subsection{Converse for Gaussian velocity prediction}
Write $\gamma=\N(0,I_d)$, $Q=Q_\gamma$ and $T_d=\{x:|\|x\|^2/d-1|\le d^{-1/4}\}$. In the three settings of Theorem~\ref{thm:main} there is a subprobability $Q'\le Q$ with
\begin{equation}\label{eq:clip}
 \|Q'\|\ge 1-\delta_d-o(1),\quad
 Q'\le e^{dA+o(d)}(\gamma\otimes\gamma),\quad
 \operatorname{supp}Q'\subseteq T_d\times T_d ,
\end{equation}
where $A=R$ for batch or exact row validity and $A=2R$ for positive row tolerance. Here $\|Q'\|$ denotes mass.

Indeed the mass lost by clipping $Q$ to $c(\gamma\otimes\gamma)$ equals $\sup_E[Q(E)-c(\gamma\otimes\gamma)(E)]$, including singular parts. For exact row validity use Theorem~\ref{thm:repr}. For approximate row validity take $m=\lceil dN^2\rceil$ in \eqref{eq:row}. In its proof take the union of the reference sections of $E\subseteq T_d\times\mathbb R^d$ with $T_d^c$. This adds only $\gamma(T_d^c)$ and bounds $Q(E)+Q(X\notin T_d)$. For batch validity take $k=\min(d,N)$, $m=d^4$, $D=T_d^c$, $\eta=d^{-1/8}$ in \eqref{eq:batch}. The probability $\gamma(D)$ is $O(d^{-1/2})$ by Chebyshev. Thus the mass lost outside $T_d$ plus the excess mass inside it is at most $\delta_d+o(1)$. Removing $Y\notin T_d$ costs a further $o(1)$ because this marginal is exactly Gaussian.

Normalize $Q'$ to a probability $Q_0$. Its mass before normalization is bounded below by a positive constant. Domination bounds its relative entropy to the Gaussian product by $dA+o(d)$. Since both squared norms divided by $d$ are $1+o(1)$, differential entropy satisfies
\[
        \mathsf h_{Q_0}(X,Y)\ge d\log(2\pi e)-dA-o(d).
\]
Put $c=\E_{Q_0}X^\top Y/d$. Bound this entropy above by the sum of those of $X$ and $Y-cX$, using the Gaussian maximum for given second moment. Their average second moments are $1+o(1)$ and $1-c^2+o(1)$, so $|c|\le u(A)+o(1)$. The transformation to $(Z_t,V)$ has absolute determinant one. With $a=1-t$, $b=t$, the same entropy bound on $Z_t$ and the velocity residual gives
\[
 \mathsf h_{Q_0}(X,Y)\le d\log(2\pi e)
       +\frac d2\log\big((a^2+b^2+2ab c+o(1))L_t(Q_0)\big).
\]
Here we subtract the full conditional mean and drop conditioning in the residual entropy. We conclude $L_t(Q_0)\ge B_t(A)-o(1)$ uniformly in time. Each nonnegative prediction loss under $Q$ dominates its loss under $Q'$ before minimizing. Hence $L_t(Q)\ge(1-\delta_d)B_t(A)-o(1)$. Integrate to obtain the lower bounds.

\section{Achieving the second rate by testing a channel}\label{sec:test}
Suppose a proposed noise sampler $K_y$ has density $k_y$ relative to $\mu$ with $0\le k_y\le s$ for all inputs. The output law when data have distribution $P$ has density $p=\E_P k_Y$. One would like to use this sampler when $p=1$, but it could be quite wrong for other distributions. We can test the output law on a small part of the sample. This is less demanding than learning it.

\begin{lemma}[A validity test]\label{lem:test}
Use $n\ge2$ iid data points to compute
\[
   U=\binom n2^{-1}\sum_{i<j}\left(\int k_{Y_i}(x)k_{Y_j}(x)\,d\mu(x)-1\right),
       \qquad \alpha=\sqrt s/n .
\]
Then for $D=\int (p-1)^2\,d\mu$,
\begin{equation}\label{eq:u}
     \E U=D,\qquad
     \Var U\le 4\alpha\sqrt{1+D}\,D+4\alpha^2(1+D).
\end{equation}
If $\alpha\le1/16$, use $K$ on a fresh data row when $U\le\sqrt\alpha$ and draw independent $\mu$ otherwise. For every $P$ the resulting noise row has TV error at most $C\alpha^{1/4}$ for a numerical constant $C$. At $D=0$ the fallback probability is at most $4\alpha$.
\end{lemma}
\begin{proof}
Write $H_{ij}=\int k_{Y_i} k_{Y_j}\,d\mu$. Since $H_{ij}\in[0,s]$ and $\E H_{ij}=1+D$, its second moment is at most $s(1+D)$. The covariance for two terms sharing an index is the variance of $\langle k_Y,p-1\rangle$ in $L^2(\mu)$. It is at most $D\|\E[k_Y\otimes k_Y]\|_{\op}$. The latter operator's Hilbert--Schmidt norm squared is $\E H_{12}^2$. Counting intersecting index pairs gives
\[
    \Var U\le \frac4n\sqrt{s(1+D)}\,D+\frac{2s(1+D)}{n(n-1)},
\]
as claimed. All integrals are finite by boundedness.

The output TV error is exactly $\Pp(U\le\sqrt\alpha)\,\TV(p\mu,\mu)$ by independence of the fresh row. For $D\le2\sqrt\alpha$ use $\TV(p\mu,\mu)\le\sqrt D/2$. Otherwise apply Chebyshev at deviation $D/2$. The bound is at most
\[
       16\alpha\sqrt{1+D}/D+16\alpha^2(1+D)/D^2=O(\sqrt\alpha),
\]
using $D>2\sqrt\alpha$. At $D=0$ apply Chebyshev directly.
\end{proof}

The test is a quadratic statistic of a kernel mean, related to maximum mean discrepancy \cite{gretton}. In the categorical example below it is the classical coincidence statistic \cite{paninski,collision}. The essential step here is to reserve the evaluated row from the test, which makes the output error the product in the proof. The test may be used once for many fresh rows. Sharing the decision can induce dependence. At the Gaussian design the entire noise list is iid even conditional on the reserved data, since both branches and the independent reserved draws have the prescribed law. Other input laws need not trigger fallback. For the cap sampler below, a changed radial distribution with a uniform direction still gives $D=0$. If $D$ stays bounded away from zero while $\alpha\to0$, the variance bound forces acceptance probability to vanish. Positivity of a dimension-dependent $D$ alone gives no such conclusion. Independent pairing under another law need not have loss $H(0)$.

\subsection{An explicit Gaussian channel}
Fix $r>0$ and $s=e^{dr}$, taking $d\ge3$ for the asymptotic construction. Given $y\ne0$, choose a direction uniformly from the cap on the unit sphere centered at $y/\|y\|$ with surface probability $1/s$. Multiply it by an independent $\chi_d$ radius. At zero use independent Gaussian noise. The density relative to $\gamma$ is $s$ on the corresponding cone and zero elsewhere for nonzero $y$. At the standard Gaussian design point its average is exactly one by rotational symmetry. The test in Lemma~\ref{lem:test} requires only pairwise cap intersection probabilities. In particular it is a precisely defined rule with no unknown nuisance parameters. The factor $s$ bounds a likelihood. Rejection of whole directions would take $s$ proposals on average. Direct sampling is possible since for uniform $U$ on the sphere, $(1+U_1)/2$ has the $\operatorname{Beta}((d-1)/2,(d-1)/2)$ law. Sample this coordinate conditional on the cap, restore an independent uniform perpendicular direction with the required length and draw the radius.

For a block of $n$ reserved rows there are $\binom n2$ pair terms. Let $f_j$ and $\overline F_j$ be the first-coordinate density and upper tail on $S^{j-1}$, extending the tail by one or zero outside its support. For centers of inner product $c\in(-1,1)$ and threshold $h$, one common cap probability is
\[
 \int_h^1 f_d(z)\,\overline F_{d-1}
 \left(\frac{h-cz}{\sqrt{(1-c^2)(1-z^2)}}\right)\,dz .
\]
Condition on the first projection. The residual direction is uniform in the perpendicular space, giving the formula. For identical centers the probability is $1/s$, and for antipodal centers it is $(2/s-1)_+$. For a zero data row the overlap of channel densities is one. See \cite{lens} for related spherical intersections. These operations presume exact real arithmetic. Finite-precision inverse tails and quadrature errors are outside the guarantee.

The cap threshold tends to $u(r)$. Indeed the density of the inner product of independent uniform directions is proportional to $(1-v^2)^{(d-3)/2}$. For $0<v<1$ the log upper-tail probability divided by $d$ tends to $\tfrac12\log(1-v^2)$ by bounding the integral above by the maximum integrand and below on $[v,v+1/d]$. The normalization has subexponential size. Consequently the conditional inner product concentrates at $u(r)$, since every fixed upward increment has exponentially smaller cap mass. Both radii divided by $\sqrt d$ tend to one, and the normalized inner product converges in probability and mean to $u(r)$.

\begin{proof}[Upper bounds of Theorem~\ref{thm:main}]
First consider approximate row validity. Choose $0<r<2R$ and reserve $n=\lfloor N/d\rfloor$ rows for the test, generating their noise independently from $\gamma$. For sufficiently large $d$, $\sqrt s/n$ is exponentially small. Apply the rule in Lemma~\ref{lem:test} to the remaining rows. The bound on each marginal is exponentially small uniformly in the data distribution, and therefore smaller than any given positive subexponential tolerance eventually. For smaller dimensions use independent noise if necessary. At the design point the \emph{entire} noise list is exactly iid Gaussian even conditional on the data reserved for testing. On a pass the remaining data are still independent and the channel has the right marginal. On a failure the remaining noise is independently regenerated. Unconditionally the fraction of reserved rows and the probability of fallback tend to zero. The three normalized products $\|X\|^2/d,\|Y\|^2/d,X^\top Y/d$ therefore converge in probability to $1,1,u(r)$, respectively. Thus scalar linear regression attains limiting risk $B_t(r)$ for each $t$, and integrated risk $H(r)$. To verify the formula, minimize the quadratic error of $\beta Z_t$ to obtain
\[
         \beta_t(c)=\frac{(b-a)(1-c)}{a^2+b^2+2ab c},\qquad
         d^{-1}\E\|V-\beta_t(c) Z_t\|^2
               =\frac{1-c^2}{a^2+b^2+2ab c}
\]
for a pair of standardized marginals with mean normalized inner product $c$. Here the marginals are exactly standard at the design point. Let $r\uparrow2R$.

For exact batch or row validity take $0<r<R$. We specialize the permutation synthesis argument of \cite{batch,masked}. At a stage with $M$ data indices left, the ideal continuation chooses one uniformly and draws from its cap channel. Couple the resulting mixture maximally to the next fresh reference noise. Equivalently, given this noise sample the auxiliary value by the conditional coupling and the index by its mixture posterior. Assign the fresh noise to that index and remove it. Averaging out the noise recovers the ideal continuation, so after averaging over previous choices the unused observations retain their iid law. At the design the empirical mixture density has pointwise mean one and variance at most $s/M$. Its expected TV distance to the reference bounds the stepwise disagreement, giving expected changed fraction at most
\[
 (2N)^{-1}\sum_{M=1}^N\sqrt{s/M}\le\sqrt{s/N}.
\]
For every input law this uses each reference noise once. Randomly permute the input first and undo that permutation at output, making the noise order uniform given its multiset. Thus the full batch has the prescribed law. At the design the disagreement fraction vanishes in expectation, so a uniform row has the same limiting normalized products as its ideal continuation. Gaussian marginal fourth moments and Cauchy--Schwarz give uniform integrability. The same regression calculation applies as $r\uparrow R$.

\medskip\noindent\textbf{Positive limiting tolerance.}
If $\delta>0$ let $\epsilon_d\to0$ be the uniform validity error bound for the base construction. With probability $(\delta_d-\epsilon_d)_+$ replace the entire noise batch by $X_i=uY_i$, where $u=u(r)$. Convexity of TV gives the required validity. For each $t<1$, the exceptional branch has limiting normalized squared interpolant norm $(au+b)^2$. Under the base rule the corresponding limit is $a^2+b^2+2ab u$, larger by $a^2(1-u^2)$. Threshold halfway between the limits. On the exceptional side predict $(1-u)Z_t/(au+b)$, which is exact on that branch. On the ordinary side predict $\beta_t(u)Z_t$. The two formulas coincide at $t=1$. Misclassification contributes $o(1)$ for every fixed $t<1$ by Cauchy--Schwarz. Indeed the normalized vector lengths have bounded fourth moments and the coefficients are uniformly bounded in $t$ for $u>0$. Dominated convergence gives the integrated upper bound with factor $1-\delta$. Taking $r$ to its stated limit finishes the proof.
\end{proof}

\begin{remark}[How many rows may be inspected together?]
The row construction can guarantee the same vanishing error for any fixed subset of $h_d$ rows whenever $\log h_d=o(d)$ and the allowed error is positive and subexponential. Indeed the noise on the test rows is independent of the data and of the test. For any other $h\le h_d$ selected indices fixed in advance, conditioning on the test decision gives either a product of $h$ copies of the channel output or a product of $h$ independent reference draws. The resulting TV error is bounded by $h$ times the row bound by product coupling. The lower bound continues to apply by marginalization. This statement concerns sets of indices fixed before the batch is observed.
\end{remark}

\subsection{What if the error is exponentially small?}
For general events the row bound \eqref{eq:row} can be sharpened by counting how many reference points belong to a section. This yields a second regime in which the exact rate is restored.

\begin{lemma}[Counting reference hits]\label{lem:count}
Let $p_x=P\{y:(x,y)\in E\}\le p$ for all $x$. Under universal row validity,
\[
          Q_P(E)\le C\big[Np+\delta(1+N\sqrt p)\big]
\]
for a universal constant $C$.
\end{lemma}
\begin{proof}
Repeat the random empirical experiment in Lemma~\ref{lem:tag} with $m=2N^2$ points. Given the reference list and $x$, count the hits $C_x=\sum_j\ind_E(x,U_j)$. Set $w=1+\sqrt{mp}$ and
\[
    f_x(v)=\min(1,\max(0,1/2+(v-mp_x)/(12w))).
\]
Compare $f_x(C_x)$ with its mean $b_x$ for a fresh independent list at this $x$. Under independent reference noise the average centered test is zero. Conditional on each list the centered test has range in $[-1,1]$, so under the actual kernel its average is at most $2\delta$.

Expose the reference indices used for sampling the data, the values at the $q\le N$ distinct indices they access, the output and the row index. At $x=X_J$ the remaining hit count $W$ is binomial with parameters $m-q,p_x$. Write $I=\ind_E(x,Y_J)$. Then $C_x\ge W+I$. Restoring $q$ fresh independent points would increase the mean of $f_x(W)$ by at most $qp_x/(12w)$ by Lipschitz continuity. On the other hand $\Var(W)\le mp$ and $|\E W-mp_x|=qp_x\le w$. Thus with probability at least $3/4$ we have $|W-mp_x|\le3w$, where an increment of one increases $f_x$ by $1/(12w)$. Conditional mean centered score is therefore at least $(3I/4-Np)/(12w)$. With probability at least $3/4$ all accessed indices are distinct, in which case the averaged data experiment is exactly iid from $P$. Hence $\E I\ge3Q_P(E)/4$. Comparing the bounds proves the result. The cell argument after Lemma~\ref{lem:tag} works for events constant on data cells. For smooth alternatives and general events approximate by finite unions of rectangles in $Q_P+Q_X\otimes P$, where $Q_X$ is the output marginal at $P$. For fixed $\epsilon>0$ discard sections of the approximant larger than $p+\epsilon$. By Markov their $Q_X$ mass vanishes with the approximation error. Apply the cell bound and then send $\epsilon$ to zero.
\end{proof}

\begin{corollary}[Accuracy bounds for Gaussian data]\label{cor:accuracy}
For row tolerance $\delta_d>0$ with $-\log(\delta_d)/d\to\lambda>0$, write $L_d^*$ for the optimal integrated risk of Theorem~\ref{thm:main}. Then
\begin{align*}
 H(\max\{R,2R-2\lambda\})&\le\liminf L_d^*\le\limsup L_d^*\\
 &\le H(\max\{R,2R-4\lambda\}).
\end{align*}
In particular the limit is $H(R)$ if $\lambda\ge R/2$.
\end{corollary}
\begin{proof}
Put $A=\max\{R,2R-2\lambda\}$. For any $\xi>0$ and any event $E$, remove sections with $p_x>p=e^{-d(A+\xi)}$. Their $Q_X$ probability is at most $\delta_d+(\gamma\otimes\gamma)(E)/p$. Lemma~\ref{lem:count} on the rest gives $o(1)$ uniformly in $E$. Thus clipping at $1/p$ loses $o(1)$ mass. Both norm restrictions also lose $o(1)$ by row validity. Apply the entropy argument and let $\xi$ tend to zero.

For the other direction the exact rule is always available. In Lemma~\ref{lem:test} change the threshold to $\tau=d\alpha$. At $D=0$ rejection is at most $4/d^2$. For $D\le2\tau$ the error is at most $\sqrt{2\tau}/2$. For $D>2\tau$ multiply the Chebyshev bound in that proof by $\min(1,\sqrt D/2)$. For $D\le1$ the product is $O(\alpha/\sqrt\tau+\alpha^2/\tau^{3/2})$, and above one it is $O(\alpha+\alpha^2)$. Thus when $\tau\to0$ the error is $O(\sqrt\tau)$ uniformly. For $0<r<2R-4\lambda$ it falls below $\delta_d$ eventually. Take the limiting rate as before.
\end{proof}

\begin{proposition}[Exponentially many inspected rows]\label{prop:h}
Suppose $(\log\ell)/d\to\theta\in[0,R]$ and every fixed $\ell$-subset of noise rows must have TV error at most $\delta_d$ relative to independent Gaussians, uniformly in $P$. For positive subexponential $\delta_d\to0$ the optimal Gaussian design risk $L_d^*$ satisfies
\[
 H(2R-\theta)\le\liminf L_d^*\le\limsup L_d^*
                   \le H(\max\{R,2R-2\theta\}).
\]
\end{proposition}
\begin{proof}
Choose a uniform $\ell$-subset independently. In Lemma~\ref{lem:tag} replace the marking probability by $k/\ell$ with $k=\min(d,\ell)$ and take $m=\lceil d^4(N/\ell)^2\rceil$. The probability of no mark in the subset is $(1-k/\ell)^\ell=o(1)$. A repeated reference index anywhere among the marked rows has probability at most $(Nk/\ell)^2/(2m)=o(1)$. On success a uniform marked index within the subset is uniform on all $N$ positions after averaging over the subset and marks. As before the averaged input is iid independent of these choices. Test for any hit between one of the $\ell$ inspected outputs and a reference point. This gives $Q_P(E)\le \delta_d+\ell m(\mu\otimes P)(E)+o(1)$ uniformly. The clipping argument yields the lower bound.

For the upper bound exact assignment always suffices at rate $R$. For $0<r<2R-2\theta$, use the test with threshold $d\alpha$ in Corollary~\ref{cor:accuracy}. Conditional on acceptance the unreserved rows have a product law. By Pinsker and $\KL(p\mu\|\mu)\le D$ the joint error is at most the acceptance probability times $\min(1,\sqrt{\ell D/2})$. This upper bound is at most $\sqrt{2\ell}$ times the corresponding bound with $\min(1,\sqrt D/2)$ used in that corollary. Hence it is $O(\sqrt{\ell d\alpha})$, exponentially small. Take the limiting rate.
\end{proof}
\subsection{Joint inspection and accuracy}\label{sec:joint}
In Proposition~\ref{prop:h} the converse tests a union of $\ell$ sections against $m$ of order $(N/\ell)^2$ up to polynomial factors, for a net scale $N^2/\ell$. The original channel test resolves squared discrepancy $D$ of order $\sqrt{s}/N$ up to polynomial factors, while product Pinsker charges $\sqrt{\ell D/2}$. Thus $\ell\sqrt{s}/N$ must be small compared with $\delta_d^2$. With $s=e^{dr}$ this gives the sufficient rate $2R-2\theta$ at subexponential tolerance, compared with $2R-\theta$ from the converse. With one row and exponential tolerance the corresponding penalties are $4\lambda$ and $2\lambda$. Exact assignment remains available at $R$. The factor of two pertains to the rate penalty. The finite-alphabet converse can expose a signed bias on many inspected symbols because copying gives exact hits on observed labels. A small Gaussian velocity residual does not imply such hits.

The two preceding bounds use only the maximum channel density in the test. A second statistic measures how often two channel draws can use the same region of noise space. It yields a strictly better sufficient rate in part of the range. We give the joint argument here, including how the two penalties combine in the converse.

\medskip\noindent\textbf{Joint exponent bound.}
Require, for every input law, TV error at most $\delta_d$ from $\gamma^{\otimes\ell}$ for every fixed set of $\ell$ output indices chosen before observing the batch. Suppose $1\le\ell\le N$, $0<\delta_d\to0$, and
\[
  d^{-1}(\log N,\log\ell,-\log\delta_d)\to(R,\theta,\lambda),
  \qquad R>0,\quad 0\le\theta\le R,\quad 0\le\lambda<\infty.
\]
Write $\rho=\theta+2\lambda$. For $r\ge0$ put
\[
 x_r=\frac{3-\sqrt{9-8e^{-2r}}}{4},\qquad
 \psi(r)=r+\log\frac{4\sqrt{1-x_r}}{(3-2x_r)^{3/2}}.
\]
Then $\psi(0)=0$ and $\psi'(r)=(1-2x_r)/(1-x_r)$ increases from zero to one. Thus $\psi$ has an inverse on $[0,\infty)$ and $0<\psi(r)<r$ for $r>0$. Define
\[
 A=\max\{R,2R-\rho\},\qquad
 B=\max\{R,\min\{2R-\rho,\psi^{-1}((2R-2\rho)_+)\}\}.
\]
At the Gaussian design the infimal integrated loss satisfies
\[
 H(A)\le\liminf L_d^*\le\limsup L_d^*\le H(B).
\]
For the infimum at each fixed time the same bounds hold with $B_t$ replacing $H$. The inequalities coincide for $\rho\ge R$, and also for $\rho<R$ with $\rho\le (2R-\rho)-\psi(2R-\rho)$. The latter condition holds on a positive interval starting at zero for every $R>0$, by continuity. For example $R=1,\rho=0.2$ gives $H(1.8)$, since $\psi(1.8)<1.6$. This includes both $\ell=1$ with $\lambda=0.1$ and $\theta=0.2$ with $\lambda=0$.

\paragraph{Converse.}
Fix $\xi>0$ and put $p=e^{-d(A+\xi)}$. We prove uniformly over measurable pair events $E$ that
\[
 Q(E)\le p^{-1}(\gamma\otimes\gamma)(E)+o(1).
\]
Remove each noise section whose data mass exceeds $p$, then each data section whose remaining noise mass exceeds $p$. The two removed parts of the event are disjoint. By the marginal guarantees their combined $Q$-mass is at most $p^{-1}(\gamma\otimes\gamma)(E)+\delta_d$. It remains to show $Q(E)=o(1)$ when every section in either direction has mass at most $p$.

Draw $m=\lceil d^4(N/\ell)^2\rceil$ iid reference points $U_j\sim\gamma$. Conditional on the list, generate the data independently. Mark each row with probability $k/\ell$ where $k=\min(d,\ell)$, sampling a marked row from a uniform list index and an unmarked row from $\gamma$. Independently select a uniform subset of $\ell$ rows. The probability of no inspected mark is $(1-k/\ell)^\ell=o(1)$. The probability of any repeated list index among the marks is at most $(Nk/\ell)^2/(2m)=o(1)$. On success choose one inspected marked row uniformly. After averaging over list values, the input is iid $\gamma$ independently of the successful sampling pattern. By symmetry the selected index is uniform after averaging over patterns. The conditional probability that its pair is in $E$ given success is therefore $Q(E)$.

For inspected noises $z=(x_1,\ldots,x_\ell)$ and $Y\sim\gamma$ define
\[
 g_z(y)=\sum_{a=1}^{\ell}\ind_E(x_a,y),\qquad
 b_z=\E g_z(Y)\le\ell p,\qquad v_z=\E g_z(Y)^2 .
\]
Under iid reference noise $\E v_z\le\ell p+\ell^2p^2\le2\ell p$ eventually by the section bounds. Call $z$ good if $v_z\le2d\ell p$. The actual probability of a bad $z$ is at most $1/d+\delta_d$, by applying validity conditional on each fixed list and inspected subset. With $w=1+\sqrt{2dm\ell p}$ put
\[
 f_z(c)=\min\{1,\max\{0,\tfrac12+(c-mb_z)/(12w)\}\}.
\]
Compare the list with a fresh independent copy $U'$ using the score
\[
 \ind_{\{z\ {\rm good}\}}
 \left[f_z\left(\sum_j g_z(U_j)\right)
 -\E_{U'} f_z\left(\sum_j g_z(U'_j)\right)\right].
\]
Independent reference noise gives zero expectation after averaging over the list. The actual mean is at most $2\delta_d$ because the score lies in $[-1,1]$ and validity applies for every list.

Expose the sampling pattern, the values of the $q$ distinct accessed indices, the fresh data, the output, the inspected subset and the row-selection coin. The unused list values are still iid. On good $z$ their total count $W$ has mean $(m-q)b_z$ and variance at most $w^2$. Replacing the fresh full list in the comparison by these $m-q$ entries costs at most $q\ell p/(12w)$ in conditional expectation by Lipschitz continuity. Keep this bound for every $q$.

When also $q\le d^2N/\ell$, the mean shift $qb_z\le d^2Np=o(1)$. By Chebyshev, $|W-mb_z|\le3w$ with conditional probability at least $3/4$ eventually. There one extra hit increases $f_z$ by $1/(12w)$, and further hits cannot lower it. The selected pair in $E$ guarantees such an accessed hit. Since $\E q\le dN/\ell$, the probability of exceeding the cutoff is at most $1/d$. Discarding these patterns only from the positive increment, and multiplying the score comparison by $12w$, gives
\[
 \tfrac34(Q(E)-o(1))\le24\delta_d w+dNp=o(1).
\]
Indeed $d^{-1}\log(\delta_d\sqrt{2dm\ell p})\to(2R-\theta-2\lambda-A-\xi)/2<0$. Clipping as in \eqref{eq:clip}, restricting both radii and letting $\xi\downarrow0$ proves the converse. The argument also works for validity restricted to smooth positive densities. For finite rectangle unions use the data-cell construction in Section~\ref{sec:tag}, observing that both section removals preserve the finite partitions. Approximate in $Q+\gamma\otimes\gamma$ at each fixed $d$ before taking limits.

\paragraph{Two statistics on one block.}
Return to the bounded channel of Lemma~\ref{lem:test}. Use $p_P=\E_P k_Y$, $D=\|p_P-1\|_2^2$, $H_{ij}=\langle k_{Y_i},k_{Y_j}\rangle$ and $a=\E_P H_{12}^2$. Let $A_0$ be a known upper bound for $a$ at the design, where $D=0$. Bars denote averages over distinct unordered pairs of a block of $n\ge2$ iid observations. Put $M=\max\{\sqrt{A_0},s/n\}\ge1$ and $\tau=M/n$. Accept if both
\[
 \overline H-1\le16\tau,\qquad \overline{H^2}\le16M^2.
\]
The common-index covariance calculation of Lemma~\ref{lem:test}, retaining $\sqrt a$ as the Hilbert--Schmidt norm, gives
\[
 \Var(\overline H)\le 4D\sqrt a/n+4a/n^2 .
\]
At the design, Chebyshev and Markov bound rejection by $4/16^2+1/16<1/8$. For the second statistic,
\[
 \E[H_{12}^2\mid Y_1]\le s\langle k_{Y_1},p_P\rangle\le s(1+\sqrt{sD}).
\]
The second moment of this conditional mean is at most the last bound times $a$, and $\E H_{12}^4\le s^2a$. Counting intersecting pairs gives
\[
 \Var(\overline{H^2})\le4s(1+\sqrt{sD})a/n+4s^2a/n^2.
\]
Suppose $D\ge2^{18}\tau$. If $\sqrt a\le nD/256$, the first statistic must deviate by at least $D/2$ to accept. The probability is at most $16/256+16/256^2<1/8$. Otherwise put $z=nD/M\ge2^{18}$. Then $a>z^2M^2/256^2$, hence $16M^2\le a/2$. Since $s/n\le M$ and $\sqrt{sD}\le M\sqrt z$,
\[
 \Var(\overline{H^2})/a^2\le4\cdot256^2(2/z^2+1/z^{3/2}).
\]
Four times this expression is below $1/8$ even at $z=2^{18}$. The second test therefore bounds acceptance in this case. The split requires no independence between the statistics.

\paragraph{Spherical overlap.}
Let $h_d$ be the cap threshold at rate $r>0$, and put $q_d=1-h_d^2\to q=e^{-2r}$. For independent design directions $y,y'$, the variable $x=(1-\langle y,y'\rangle)/2$ has density $c_d[4x(1-x)]^{(d-3)/2}$ with $c_d=O(\sqrt d)$. Eventually $h_d>0$. A common point must project at least $h_d/\sqrt{1-x}$ on the normalized sum of the directions, which is impossible up to null sets for $x\ge q_d$.

For a uniform direction the probability of projection at least $v\in[0,1]$ is at most $(1-v^2)^{(d-1)/2}/2$. In the normalized Gaussian representation condition on the squared norm of the other $d-1$ coordinates, use $\overline\Phi(t)\le e^{-t^2/2}/2$ for $t\ge0$ and integrate the chi-square Laplace transform. Now $H_{12}$ is $s^2$ times the intersection probability. Squaring and integrating against the density of $x$, dropping a remaining factor $((q_d-x)/(1-x))^2\le1$, gives the usable bound
\[
 \E_\gamma H_{12}^2\le A_0
 =\frac{c_ds^4}{4}\left[\max_{0\le x\le q_d}
  2\sqrt{\frac{x}{1-x}}(q_d-x)\right]^{d-3}
\]
for all sufficiently large $d$. The maximizer solves $3x-2x^2=q_d$ at the smaller root. Since $q=x_r(3-2x_r)$,
\[
 \lim d^{-1}\log A_0=4r+\log\left[2\sqrt{x_r/(1-x_r)}(q-x_r)\right]=\psi(r).
\]
For comparison, a uniform partition with $s$ equal cells and a channel sampling in the input cell has second moment $s$.

\paragraph{Amplification.}
Reserve an odd number of independent blocks asymptotic to $d^2$ of size $n=\lfloor N/d^3\rfloor$. Draw independent reference noise for the reserved rows. Apply the channel independently to fresh rows if a majority passes and use independent reference noise otherwise. Hoeffding's inequality bounds both design rejection and acceptance at $D\ge2^{18}\tau$ by $e^{-cd^2}$ for some $c>0$. The remaining rows have a product law conditional on the decision. For smaller $D$ use $\KL(p_P\mu\|\mu)\le D$ and Pinsker. The uniform TV error on any fixed inspected subset is at most
\[
 e^{-cd^2}+\sqrt{2^{17}\ell\tau}.
\]
Because $\limsup d^{-1}\log\tau\le\max\{r-2R,\psi(r)/2-R\}$, this is below $\delta_d$ eventually whenever $r<2R-\rho$ and $\psi(r)<2R-2\rho$. Use exact assignment at smaller dimensions if needed. At the design the reserved fraction and fallback probability vanish, so the cap regression calculation gives limiting loss at most $H(r)$, or $B_t(r)$ at a fixed time. Approach the feasible boundary from below and also use exact assignment at rate $R$. This proves the joint bound.\hfill$\square$

\subsection{A single coupling along the whole path}\label{sec:common}
When $B<A$, the preceding estimates need not be sharp. The small-rate analysis in \cite{modes} obtains the rate $A$ for $0<R\le0.002$ by cancelling selected spherical harmonics. At larger rates the angular constraints in \cite{angle} can strengthen the converse. One must also keep the order of optimization fixed. Even if the best risk at each interior time is known, the attaining law may vary with time \cite{bridge,twotimes}. That freedom is absent in $L$.

\paragraph{What the companion reduction gives.}
Here we record the more specific bounds with their dependencies. The proofs and integer calculations are supplied separately in the supplement. For $0<\rho\le R/2$ let $B_4=2R-2\rho$ and $A=2R-\rho$. For $m\ge1$ let $k$ be a nonnegative density relative to $\gamma_m\otimes\gamma_m$, with both marginals equal to standard $m$-dimensional Gaussian measure. Define
\[
 C_4(k)=\int \prod_{i,j=1}^{2}k(x_i,y_j)\,
 d\gamma_m(x_1)d\gamma_m(x_2)d\gamma_m(y_1)d\gamma_m(y_2).
\]
The common-coupling formula of \cite{cycle} identifies $\lim_d L_d^*$ under the all-laws inspection hypothesis of Section~\ref{sec:joint} with
\[
 J_*(A,B_4)=\inf_{m,k,f}\frac1m\int_0^1
 \E_{k}\|Y-X-f(t,(1-t)X+tY)\|^2\,dt ,
\]
where $\log\|k\|_\infty\le mA$, $\log C_4(k)\le mB_4$ and $f$ is jointly measurable. Here $m$ ranges over finite positive integers, one $k$ is used throughout, and the pair need not be jointly Gaussian. In the reduction, the converse approximates the pair law in TV with asymptotic upper bounds on both exponents. The construction uses \emph{strict} slack in both bounds. Independent padding of tensor products removes the slack for this limiting infimum. The assertion does not imply implementability of each boundary sequence or attainment at a finite $m$. The four-cycle bound for a general kernel needs the additional perturbation argument in \cite{cycle}. It does not follow from the two channel tests alone.

\paragraph{An unresolved example.}
For $R=1$ and $\rho=0.4$ the current bounds from the companion calculations \cite{posterior,layered} are
\[
 \boxed{0.042600\ \le\ J_*(1.6,1.2)\ \le\ 0.051576.}
\]
The width is $0.008976$. The separate interior-time optima integrate to about $0.04114374$ in this example \cite{bridge,twotimes}. That number is unattainable by a single coupling under these bounds. The following details indicate what has to be proved beyond the scalar calculations.

For the lower bound write $c=\E X^\top Y/m$, $q=1-c^2$ and $T_h=\sqrt h\,Y+Z$ with independent standard Gaussian $Z$. Put
\[
 G(h)=\exp\{2\calI(Y;T_h\mid X)/m\},\qquad
 e(h)=m^{-1}\E\|Y-\E[Y\mid X,T_h]\|^2 .
\]
The vector information--MMSE identity \cite{immse}, conditional on $X$, gives $(\log G)'=e$ in integrated form. Finite second moments justify averaging. The density budget gives $\calI(X;Y)\le1.6m$, so Gaussian maximum entropy for the posterior gives $e(h)G(h)\ge e^{-3.2}$. For $s<h$, a scalar linear update of the posterior at $s$ with an independent observation of signal-to-noise ratio $h-s$ gives
\[
 e(h)\le\frac{e(s)}{1+(h-s)e(s)},\qquad
 G(h)\ge G(s)/(1-(h-s)e(h)).
\]
The second inequality integrates the first rearranged as a lower bound at each earlier ratio. The denominator is positive.

The additional input in \cite{posterior} is a four-cycle entropy comparison with an auxiliary depending on the nonlinear posterior mean. In the notation of that proof, a fresh standard Gaussian $Z'$ and an auxiliary $W=F(X,T_h)+\sqrt{(v-h)\eta}\,Y+\sqrt\eta\,Z'$ with $v>h$, $\eta>0$, $\E\|W\|^2=m$ give, at $t_*=\E W^\top Y/m$,
\[
 \log G(v)\ge\log\eta-1.2-\tfrac12\log[(1-r_*)^3(1+r_*)]
 +\frac2m\{\calI(T_h;W\mid X,Y)+\calI(T_h;Y\mid X,W)\},
\]
where $r_*=(\sqrt{1+8t_*^2}-1)/2$. Indeed the Gaussian square inequality of \cite{mirrors} has correction $(-4J+2K)/m$ with $J$ the expected conditional divergence of $W$ given $(X,Y)$ from $\gamma_m$, and $K$ that given $X$. Here $J=-m\log\eta/2-\calI(T_h;W\mid X,Y)$ and $J-K=m\log G(v)/2-\calI(T_h;Y\mid X,W)$ by combining the two independent observations. This explains the signs of both charges.

The choices and interval comparisons in \cite{posterior} yield $G(19)>1.919$ in general and $G(19)>1.927$ for $q\le0.080$. Applying these tests to both endpoints and using the angular comparison there gives a lower certificate exceeding $0.042600$ on 1,971 correlation cells and 1,009,152 angular boxes, with the exterior ranges bounded separately. The certificate uses directed integer arithmetic. The transfer from noisy observations to interpolation angles is essential. The two posterior bounds alone are insufficient.

For the upper bound \cite{layered} builds coordinate groups using a fixed realization of skew matrix fields evaluated at the previous group's midpoint. A two-stage predictor uses earlier observations. Truncation and repair of marginal deficits enforce the two budgets while preserving the loss up to a vanishing error. The limiting density and cycle exponent estimates before window errors are below $1.599434$ and $1.199854$. Keeping the unexpanded estimator gain in the independent calculation gives the stated upper bound. More explicitly, with $z=e^{-1.4494}$, $\xi=\arcsin z$, $w=25.5$ and $a,b$ the squared first and third semicircle coefficients in \cite{layered}, define
\[
 v=w^2\sin^2 u,\qquad F(v)=v(1-ae^{-v}),\qquad
 g(u)=ae^{-F(v)}+be^{-3F(v)}.
\]
The bound is $z\xi(1-(2/\xi)\int_0^{\xi/2}g(u)\,du)$. The certificate uses 8,192 midpoint intervals and $|g''|\le30000$, giving error at most $30000\xi^2/(96\cdot8192^2)$ in the average. Its rounded upper endpoint is below $0.051576$. This is a bound on an idealized construction. Neither end of the interval is claimed to be the optimum.

We next prove the corresponding necessity and sufficiency statement for copying on a finite alphabet.

\section{The same separation on a finite alphabet}\label{sec:discrete}
One can see the change of exponent without geometry, asymptotic Gaussian calculations, or a velocity loss. Let $\mu$ be uniform on $M$ symbols. Measure the probability of copying a uniformly selected data symbol at $P=\mu$, still requiring validity for every input law on these symbols.

\begin{corollary}[Agreement]\label{cor:agree}
Suppose $M\to\infty$. Under exact row validity the probability of agreement is at most $N/M$, with exact optimum $1-(1-1/M)^N$ when $N\le M$. Under vanishing batch error it tends to zero when $N/M\to0$. If $N/M\to\infty$, exact batch validity allows agreement tending to one.

Under vanishing row error, agreement tends to zero when $N/\sqrt M\to0$. When $N/\sqrt M\to\infty$ there are rules with both row error and disagreement tending to zero. In particular, for $N=\lceil M^{3/4}\rceil$, changing the requirement from exact to vanishing row error changes the best limiting agreement from zero to one.
\end{corollary}
\begin{proof}
For exact row validity apply $Q_P\le N(\mu\otimes P)$ on the diagonal. For the exact formula, condition on the empirical multiset. The best agreement is the sum of the minima of each empirical frequency and $1/M$ since the conditional noise law is uniform. This is attainable. Use a maximal coupling of the empirical distribution and uniform, sampling noise from its conditional law at each observed symbol. When $N\le M$ the sum equals the fraction of distinct symbols present in the alphabet, with expectation $1-(1-1/M)^N$. For approximate batch validity apply \eqref{eq:batch} with $D=\varnothing$, send $\eta\downarrow0$, and choose $m\to\infty$ slowly enough that $Nm/M\to0$, $k=\min(N,m^{1/4})$. For the high-sample batch construction match equal symbols in independent lists as much as possible and randomize ordering as before. The unmatched fraction is the TV between the two empirical histograms, whose expectation is at most $\sqrt{M/(2N)}$ by Cauchy--Schwarz and the binomial variances.

For approximate row validity \eqref{eq:row} gives an upper bound $\delta+m/M+\binom N2/m$. Choose $m=\lceil N\sqrt M\rceil$. For achievability use the copy channel $K_y=\delta_y$, whose density is at most $M$, and test on all rows except the one being generated. Lemma~\ref{lem:test} applies separately at every index, with $n=N-1$. There is no requirement that the tests be independent. At uniform data the tester accepts with probability tending to one. The coincidence statistic can be computed once from the counts and adjusted in constant time per held-out symbol.
\end{proof}

The copy rule is deliberately simple. It exposes a genuine distinction between two notions of noise validity. Repeating a value that already appears in the data can be useful for this objective and undesirable for other objectives. The result does not imply that the output batch supplies fresh independent randomness.
\subsection{The price of accuracy on an alphabet}\label{sec:accuracy}

How small can the row error be while still allowing the kernel to copy most of the data? Let $U$ be uniform on $[M]$ and write $A_U=\Pp_U(X_J=Y_J)$. Require $\TV(\calL_P(X_J),U)\le\delta$ for every law $P$ on $[M]$. The collision statistic and paired perturbations used in uniformity testing \cite{paninski,collision} give the sample scale. For the converse we must also show why validity constrains a kernel free to output any symbol, observed or unseen.

\begin{theorem}\label{thm:copy}
For even $M\ge16$ and $0\le\delta\le1/8$, the least sample size permitting $A_U\ge0.9$ is
\[
   \Theta\!\left(\min\{M,\sqrt M/\delta^2\}\right),
\]
with absolute constants and the second term infinite at $\delta=0$. If $M\to\infty$, $N=o(M)$ and $\delta\to0$, optimal agreement tends to one if and only if $N\delta^2/\sqrt M\to\infty$. It tends to zero if $N\delta^2/\sqrt M\to0$.
\end{theorem}

\begin{proof}
\emph{A constraint on observed symbols.}
Suppose $N\le M/2$ and put $\beta=N/(M-N)$. Draw a uniformly random balanced sign vector $s$ by choosing a uniform perfect matching of the alphabet and independently assigning opposite signs in each pair by a fair coin. Fix $0<h<1$ and let $B$ be the mixture of $P_s^{\otimes N}$ for $P_s(j)=(1+hs_j)/M$. For every input list $y$ with set of observed symbols $S(y)$, we claim
\[
    \E[s_j\mid Y^N=y]\ge h\big(\ind_{\{j\in S(y)\}}-\beta\big).
\]

Conditional on the matching and the data, an absent symbol whose partner appears $k$ times has posterior mean $-\tanh(k\operatorname{arctanh}h)\ge-kh$ by the addition formula for $\tanh$. Summing over absent symbols gives at least $-Nh$ because their partners are distinct. The bound survives averaging over the posterior on matchings. The absent symbols have equal posterior means by symmetry and number at least $M-N$, giving the claim for each of them.

For an observed symbol $j$, first omit its occurrences from the likelihood product. Its mean $a$ under the resulting posterior is at least $-h\beta$ by the absent-symbol argument for the shorter list. Restoring one factor $1+hs_j$ updates the mean to
\[
    \frac{a+h}{1+ha}\ge\frac{h(1-\beta)}{1-h^2\beta}\ge h(1-\beta),
\]
using monotonicity in $a$ and $\beta\le1$. Each further factor can only increase the mean.

Since $s$ is balanced, validity gives $\E_{P_s}s_{X_J}\le2\delta$ for each $s$. Conditional on the input, $X_J$ is independent of $s$. Applying the claim at $j=X_J$ and averaging gives
\[
    \Pp_B(X_J=Y_J)\le\Pp_B(X_J\in S(Y^N))\le u,\qquad
    u=\beta+2\delta/h.
\]

\emph{Transfer to the uniform law.}
Write $L=\dd B/\dd U^{\otimes N}$. By Jensen's inequality we may bound its second moment by averaging second moments for fixed matchings. For a fixed matching, expand the square using two independent choices of orientations. Their products on the pairs are independent fair signs $\epsilon_i$. Independence of the $N$ draws gives
\[
 \E_U L^2
 \le \E\left(1+\frac{2h^2}{M}\sum_{i=1}^{M/2}\epsilon_i\right)^N
 \le \cosh(2Nh^2/M)^{M/2}
 \le \exp(N^2h^4/M).
\]
The likelihood ratio remains $L$ after adjoining the output and $J$. Apply Cauchy--Schwarz to $1-L$ and the centered agreement indicator to obtain
\begin{equation}\label{eq:binary}
   A_U-u\le\sqrt{c A_U(1-A_U)},\qquad c=\exp(N^2h^4/M)-1 .
\end{equation}
For $u<1$ this gives $A_U\le(2u+c+\sqrt{c^2+4cu(1-u)})/(2(1+c))$.

If $N\le M/8$, $\delta>0$ and $N\delta^2/\sqrt M\le1/64$, take $h=4\delta$. Then $u\le1/7+1/2$ and $c\le e^{1/16}-1\le1/15$, giving $A_U\le u+\sqrt c/2<0.78$. At zero tolerance Theorem~\ref{thm:repr} gives $A_U\le N/M$.

Now suppose $N=o(M)$ and $\delta\to0$. On any subsequence with positive tolerance and bounded $N\delta^2/\sqrt M$, the same choice $h=4\delta$ keeps $c$ bounded and $u\to1/2$, so \eqref{eq:binary} precludes $A_U\to1$. If $N\delta^2/\sqrt M\to0$, take $b=\min(1,M^{1/4}/\sqrt N)$ and $h=\sqrt{\delta b}$ on the positive-tolerance indices. Then $\delta/b\to0$, so both $u$ and $c$ vanish. The exact bound handles any zero-tolerance indices.

\emph{Constructions.}
Conditional on the multiset, couple each input symbol maximally to $U$ using its empirical law $f$. Each output row is uniform and conditional disagreement is $\TV(f,U)$. At $P=U$, multinomial variances and Cauchy--Schwarz give $\E_U\TV(f,U)\le\sqrt{(M-1)/N}/2$, so $25M$ rows suffice.

For $\delta>0$ let $n=N-1\ge2$, $a=n(n-1)$ and $\lambda=n\delta^2/\sqrt M$. To generate each row, count the unordered equal pairs $C$ among the other $n$ inputs. Copy the held-out symbol if $\widehat D=2MC/a-1\le2\delta^2$, and otherwise draw independently from $U$. Write $p_j=P(j)$, $s_\ell=\sum_j p_j^\ell$ and $D=Ms_2-1=\E_P\widehat D$. Pair indicators have variance $s_2-s_2^2$. The $a(n-2)$ ordered pairs of distinct indicators sharing an index have covariance $s_3-s_2^2$, and disjoint pairs are independent. Hence
\begin{equation}\label{eq:sig}
\begin{aligned}
 \Var_P\widehat D
 &=\frac{4(n-2)M^2}{a}(s_3-s_2^2)
     +\frac{2}{a}\big(M(1+D)-(1+D)^2\big)\\
 &\le V(D),\qquad
 V(D)=\frac4n(D+\sqrt M D^{3/2})+\frac{2M}{a}(1+D).
\end{aligned}
\end{equation}
Indeed $M^2(s_3-s_2^2)=D-D^2+M^2\sum_j(p_j-1/M)^3$, and the sum is at most $(D/M)^{3/2}$ by comparison of the $\ell_3$ and $\ell_2$ norms.

Assume $\lambda\ge4$. At $U$ the variance is $2(M-1)/a$, so rejection has probability at most $1/\lambda^2$ by Chebyshev and $a\ge n^2/2$. At any $P$, independence of the held-out row gives TV error exactly $\Pp_P(\widehat D\le2\delta^2)\TV(P,U)$. Since $\TV(P,U)\le\sqrt D/2$, the error is at most $\delta$ for $D\le4\delta^2$. Otherwise acceptance requires a deviation exceeding $D/2$. Chebyshev and \eqref{eq:sig} give
\[
 \frac{\TV(\calL_P(X_J),U)}{\delta}
 \le\frac{2V(D)}{\delta D^{3/2}}
 \le\frac{4}{\lambda\sqrt M}+\frac{8\delta}{\lambda}
      +\frac{1+4\delta^2}{\lambda^2}<1 .
\]
Thus $1+\lceil4\sqrt M/\delta^2\rceil$ rows suffice, and agreement tends to one as $\lambda\to\infty$.
\end{proof}

\subsection{From one inspected output to many}\label{sec:many}
Let $1\le \ell\le N$. For each set of $\ell$ distinct row indices fixed in advance, require the joint output on those indices to have TV distance at most $\delta$ from $U^{\otimes\ell}$, uniformly over $P$. The kernel may create arbitrary dependencies subject to these constraints. Product approximation has been studied in multi-sampling \cite{cheu,asoodeh}. Here a converse must cover dependent outputs even when agreement with the data is the objective.

\begin{theorem}[Growing subsets]\label{thm:many}
Let $M$ tend to infinity through even values, $N=o(M)$ and $\delta\to0$. The optimal agreement at $U$ tends to one if and only if
\[
                  \Lambda=\frac{N\delta^2}{\ell\sqrt M}\longrightarrow\infty.
\]
It tends to zero when $\Lambda\to0$.
\end{theorem}

\begin{proof}
For sufficiency reserve $n=o(N)$ observations with $n\delta^2/(\ell\sqrt M)\to\infty$. Give these observations independent uniform noise. Use their collision test jointly for the remaining observations, with acceptance threshold $\delta^2/\ell$ on $\widehat D$. Copy all remaining rows on acceptance and generate independent uniform noise on rejection. At $U$ the rejection probability is $o(1)$ by \eqref{eq:sig}. The TV for any inspected subset is bounded by
\[
 \Pp_P(\mathrm{accept})\,\TV(P^{\otimes\ell},U^{\otimes\ell})
       \le \Pp_P(\mathrm{accept})\min(1,\sqrt{\ell D/2})
\]
by independence of the reserved data, Pinsker's inequality and $\KL(P\|U)\le D$. For $D\le 2\delta^2/\ell$ this suffices. Otherwise apply Chebyshev at $D/2$ and \eqref{eq:sig}. Writing $b=\delta/\sqrt\ell$, the ratio of error to allowance is at most $4V(D)/(bD^{3/2})$, uniformly $o(1)$ since $D>2b^2$ and $nb^2/\sqrt M\to\infty$.

For necessity use the balanced sign mixture $B$ of Theorem~\ref{thm:copy}. Inspect a uniformly random ordered subset of $g=\min(\ell,\lfloor\sqrt M\rfloor)$ indices and let $T$ be the set of \emph{distinct} output labels in the subset. Use any contrast $h$ satisfying
\[
                 M^{-1/4}\le h\le 1/\sqrt g,\qquad h<1.
\]
We will prove
\begin{equation}\label{eq:multib}
   \Pp_B(X_J=Y_J)\le C\frac{\delta}{h\sqrt g}+o(1)
\end{equation}
uniformly in this range.

\medskip\noindent\emph{A posterior bound with revealed signs.}
Condition on the data, all the kernel randomness and the inspected indices. Now expose the signs of the labels in $T$ in any order determined by this conditioning. After revealing $r<g$ of them the unrevealed signs have known total of magnitude at most $r$. Their joint law is uniform subject to this total, tilted by $\prod_j(1+hs_j)^{c_j}$ on the remaining labels, where $c_j$ is the input count.

If we omit the factors of a particular remaining label $j$, its posterior mean is at most $r/(M-r)$. Indeed under the untilted law conditioning on $s_j=+1$ gives one fewer plus among the other signs than conditioning on $s_j=-1$. The two uniform subsets of plus positions can be nested. The tilt on the other labels is increasing, so can only reduce the odds of a plus at $j$. Restoring the $c_j$ factors increases the mean to at most $r/(M-r)+c_jh$, by iterating the increasing update $(a+h)/(1+ha)$ from the nonnegative upper bound, where each increment is at most $h$. Thus the sum of posterior means on all remaining observed labels is at most $Nr/(M-r)+Nh$. All remaining absent labels have the same posterior mean. Using their number and the known total, each has mean at least
\[
       -e,\qquad e=\frac{g+Ng/(M-g)+Nh}{M-g-N}=o(h).
\]
Here $g\le\sqrt M$, $h\ge M^{-1/4}$ and $N=o(M)$. Omitting and then restoring a present label's factors as in Theorem~\ref{thm:copy} gives a lower bound $h-e$ for that label, for large $M$. This bound holds for every preceding sign pattern of positive probability.

\medskip\noindent\emph{A bounded test.}
The signs exposed on $T$ therefore dominate independent signs with means $h\ind_{\{j\in S(Y^N)\}}-e$ by sequential coupling with common uniforms. Put
\[
       F=\max(-1,\min(1,(8\sqrt g)^{-1}\textstyle\sum_{j\in T}s_j)).
\]
For independent fair signs its expectation is zero. Raising the means of the $K=|T\cap S(Y^N)|$ observed labels from zero to $h$ increases its expectation by at least $Kh/(16\sqrt g)$. Indeed while raising one mean the other sum has mean between zero and $\sqrt g$ and variance at most $g$. With probability at least $1/2$ its magnitude is at most $4\sqrt g$, where both choices of the sign are in the linear region. Lowering all means by $e$ then costs at most $e\sqrt g/8$ by Lipschitz continuity. Stochastic domination gives this same lower bound on the conditional expectation of $F$.

For each fixed balanced $s$, the reference output law has mean test score zero by symmetry. Thus $\E_B F\le2\delta$. The expected number of excess repetitions in the subset is at most $\binom g2/M+g\delta$ by TV. Every agreeing index contributes an observed label, so
\[
  \E_B K\ge g\Pp_B(X_J=Y_J)-\binom g2/M-g\delta.
\]
Combining these inequalities gives \eqref{eq:multib}.

\medskip\noindent\emph{Transfer.}
Write $\Lambda_g=N\delta^2/(g\sqrt M)$. On indices where $g<\ell$, $\Lambda_g\to0$ since $N=o(M)$. Thus boundedness or convergence to zero of $\Lambda$ passes to $\Lambda_g$. In the bounded case take $h=\max(M^{-1/4},K_0\delta/\sqrt g)$ for a sufficiently large constant $K_0$. This lies in the allowed range eventually. Equation~\eqref{eq:multib} bounds mixture agreement away from one, and $N^2h^4/M$ stays bounded. The same centered indicator argument as \eqref{eq:binary}, with mixture agreement in place of $u$, excludes convergence to one at $U$.

If $\Lambda_g\to0$, let $b=\min(g^{-1/2},M^{1/4}/\sqrt N)$. This gives $\delta/(b\sqrt g)\to0$. Choose
\[
 h=\max(M^{-1/4},\sqrt{b\delta/\sqrt g}).
\]
This is admissible eventually, $\delta/(h\sqrt g)\to0$, and $N^2h^4/M\to0$ since $N=o(M)$ and $N^2b^4/M\le1$. The transfer bound now gives agreement tending to zero at $U$.
\end{proof}

For example, when $\ell$ grows like $M^\theta$ and $\delta$ vanishes more slowly than every power of $M$, the critical exponent of the sample size for agreement approaching one is $\min(1,1/2+\theta)$ for $0\le\theta\le1$. Above the linear scale an exact full-batch permutation works. The theorem leaves the critical window itself open.

\subsection{Certified finite comparisons}\label{sec:cert}
At $M=2^{32}$ and $N=2^{24}$ the following numbers use analytic inequalities with directed rounding. The upper bounds apply to every rule. The last line exhibits one rule.
\begin{center}
\begin{tabular}{rll}
\toprule
Allowed row TV & Agreement at $U$ & Method\\
\midrule
0 & $0.003899$ (rounded) & Exact optimum\\
0.001 & $\le0.137651$ & Posterior bound \eqref{eq:binary}\\
0.01 & $\le0.698557$ & Posterior bound \eqref{eq:binary}\\
0.071431 & $\ge0.928638$ & Copy if $C\le33420$\\
\bottomrule
\end{tabular}
\end{center}
For the two upper bounds we minimize the right-hand root after \eqref{eq:binary} over $h=j/1024$, $1\le j<1024$. We bound $e^x$ above by $(1-x/64)^{-64}$ for $x<64$ and otherwise use the trivial probability bound. For the constructive certificate put $\tau_k=2Mk/a-1$ for $a=(N-1)(N-2)$. At the uniform law use Cantelli's inequality for rejection at $\tau_{k+1}$. For arbitrary data the row error is at most
\[
  \min(\sqrt D/2,1-1/M)
       \frac{V(D)}{V(D)+(D-\tau_k)_+^2}
\]
by the opposite one-sided inequality and \eqref{eq:sig}. On $0\le\sqrt D\le2$ use intervals of width $1/8192$, taking the upper endpoint in the first factor and the lower in the second. The second factor is nonincreasing because $V(D)/(D-\tau_k)^2$ decreases above the nonnegative threshold. Extend the final interval to infinity with the saturated first factor. The scripts use integer cross-products, replacing $\sqrt M$ in the variance by its ceiling. They choose $k$ to minimize the larger of the disagreement and TV bounds over a specified integer range.

We separately simulated 196,608 independent batches across 24 settings, with two alphabet sizes, a uniform law and eleven alternatives at each size. At $M=65{,}536$, $N=4{,}096$, $k=149$, uniform agreement was $0.97007$ versus $0.06067$ under the exact construction, a paired difference of $0.90940$ with standard error $0.00187$. The certified worst-case TV upper bound at that setting was $0.21625$. With data uniform on half the alphabet the rule almost always fell back, giving agreement $0.00002$ versus $0.05876$ for the exact rule. Performance at the design point need not persist elsewhere. The supplement provides raw count statistics, stress tests and small-instance enumeration. A separate check of the sequential sign step in Theorem~\ref{thm:many} used exact rational arithmetic on 247,343 posterior configurations over five settings, up to $M=4096$ and $g=48$. All satisfied both one-sided bounds.

\section{Changing the family of data laws}\label{sec:polar}
The preceding converse uses a rich family of alternatives. Restricting the data family changes the complete sufficient statistic and hence the freedom available for coupling. The following rule preserves the \emph{entire} Gaussian noise batch exactly without knowing the data covariance.

Let $Y$ now denote the $N\times d$ matrix of iid data rows from $\N(0,\Sigma)$ with unknown positive definite $\Sigma$. The mean is known to be zero. Draw $G$ independently with iid standard normal entries. Take the singular value decomposition
\begin{equation}\label{eq:polar}
             YG^\top=U\Lambda V^\top,\qquad X=UV^\top G .
\end{equation}
Use full orthogonal matrices, allowing reflections. Only their action on $G$ matters. This is ordinary orthogonal Procrustes alignment on the \emph{sample index} axis. It mixes whole rows. For $N\ge d$, use thin QR factorizations $Y=Q_Y R_Y$, $G=Q_G R_G$. Compute a $d\times d$ decomposition $R_YR_G^\top=U_0\Lambda_0 V_0^\top$ and return $Q_Y U_0 V_0^\top R_G$. This uses $O(Nd^2+d^3)=O(Nd^2)$ dense arithmetic operations. For $N<d$ forming the $N\times N$ product and taking its SVD uses $O(N^2d+N^3)$ operations.

\begin{theorem}[Universal optimality for Gaussian data]\label{thm:polar}
The rule \eqref{eq:polar} produces iid $\N(0,I_d)$ rows for every $\Sigma\succ0$. Among all randomized kernels with this simultaneous guarantee it minimizes $\E\|X-Y\|_F^2$ at every $\Sigma$, including when $N<d$. The minimum is
\begin{equation}\label{eq:cost}
 N(d+\tr\Sigma)-2\E\|YG^\top\|_* ,
\end{equation}
where $\|\cdot\|_*$ is the sum of singular values.
\end{theorem}

\begin{proof}
The complete sufficient statistic for the Gaussian family is $T=Y^\top Y$. Take the standard Gaussian law as reference. Every likelihood ratio is a constant times $\exp\{\tr(DT)\}$ with $D=(I-\Sigma^{-1})/2$ ranging over a neighborhood of zero. A bounded function of $T$ with mean zero for every $\Sigma$ defines a finite signed measure with Laplace transform zero in that neighborhood. Uniqueness gives zero almost everywhere. The reference \emph{law} of $T$ suffices even when sample covariances are singular.

For any universally valid kernel the conditional probability of an output event given $T$ is the same function of $T$ for every parameter, by sufficiency. Its expectation is the specified noise probability for every $\Sigma$. Completeness implies independence of $X$ and $T$. In particular the two Gram matrices $S=X^\top X$ and $T$ are independent and have fixed respective laws. Pointwise,
\[
       \tr(X^\top Y)\le\|Y X^\top\|_*=\tr\sqrt{S^{1/2}TS^{1/2}} .
\]
The equality follows from the nonzero eigenvalues of the matrix products. The expectation on the right is fixed for all allowable kernels. Formula \eqref{eq:polar} attains this bound at $S=G^\top G$.

To prove validity, condition on $G^\top G$ and $T$. The input law is invariant under simultaneous left multiplication of both batches by any orthogonal matrix. The maximizing output is equivariant. When $N\le d$, $YG^\top$ is nonsingular almost surely by absolute continuity and the nonzero determinant polynomial. When $N>d$ it has rank $d$ almost surely, and the optimal orthogonal map is fixed on its right singular span, the column space of $G$. The choice on the orthogonal complement has no effect. The output Gram matrix is $G^\top G$. Matrices with this Gram matrix form a single compact orbit under left rotations, since an isometry of column spans extends to an orthogonal map. There is one invariant probability on that orbit, obtained by a Haar rotation. Thus $X$ conditional on the Grams has the same law as $G$ conditional on $G^\top G$. Averaging proves validity and hence \eqref{eq:cost}.
\end{proof}

The trace formula is the familiar Bures--Wasserstein expression \cite{bures}. Shared rotations give optimal couplings between compact orbits \cite{orbit}. The statistical point is why these orbit labels must be independent for \emph{any} eligible rule, including those that never compute a rotation.

\subsection{A finite spectral estimate}
Write $b_1\ge\cdots\ge b_d$ for the eigenvalues of $\Sigma^{1/2}$. For independent standard Gaussian arrays $Z,G$ put
\[
 P_N(b)=\frac1N\E\|Z\operatorname{diag}(b)G^\top\|_*,\qquad
 D_N(b)=\sum_i b_i-P_N(b).
\]
By rotational invariance $P_N$ gives the expected score in \eqref{eq:cost} per row. If $\Sigma$ is known, $X=Y\Sigma^{-1/2}$ has the prescribed law and achieves expected cost $\sum_i(b_i-1)^2$ per row, optimal by coordinatewise Cauchy--Schwarz in the eigenbasis. Requiring validity at all covariances adds exactly $2D_N(b)$.

\begin{theorem}[Cost of unknown covariance]\label{thm:spectrum}
For all $N,d$ and all nonincreasing nonnegative spectra,
\[
 \frac16\sum_i b_i\min(i/N,1)\le D_N(b)
                       \le\sum_i b_i\min(i/N,1).
\]
\end{theorem}
\begin{proof}
For the upper bound align the Gram--Schmidt frames of the first $\min(N,d)$ columns of the independent arrays in their given order. Each upper triangular factor has centered entries above the diagonal and a $\chi_{N-i+1}$ variable on the diagonal in position $i$. The remaining columns are independent of the alignment. The optimal score is at least
$N^{-1}\sum_{i\le\min(N,d)}b_i(\E\chi_{N-i+1})^2$.
The Gaussian Poincar\'e inequality gives $\Var(\chi_j)\le1$ since the norm is 1-Lipschitz. Thus $(\E\chi_j)^2\ge j-1$.

For the lower bound $D_N$ is superadditive by the nuclear norm triangle inequality. Write $b=\sum_{k=1}^d(b_k-b_{k+1})\ind_{[k]}$ with $b_{d+1}=0$. It suffices by homogeneity to treat the first $k$ columns, all with weight one. Restrict $Z,G$ to these columns. Let $W=Z^\top Z$, $S=G^\top G$, $J=W-S$, and let $\widehat G$ be optimally aligned to $Z$. Symmetry of $J$ gives
\[
 \tr J^2=\langle Z-\widehat G,(Z+\widehat G)J\rangle_F,\qquad
 (Z+\widehat G)^\top(Z+\widehat G)\preceq 2(W+S).
\]
By Cauchy--Schwarz,
\begin{align*}
 D_N(\ind_{[k]})&=\frac{\E\|Z-\widehat G\|_F^2}{2N}\\
 &\ge\frac{(\E\tr J^2)^2}{4N\E\tr[J^2(W+S)]}
  =\frac{k(k+1)^2}{2(k^2+2Nk+2N+3k+4)} .
\end{align*}
For the last equality, $\E\tr J^2=2Nk(k+1)$ and $\E\tr[J^2(W+S)]=2\E\tr(W^3-NW^2)$. The moments are
\begin{align*}
 \E\tr W^2 &= Nk(N+k+1),\\
 \E\tr W^3 &= Nk(N^2+k^2+3Nk+3N+3k+4).
\end{align*}
Indeed a summand of the cube for three distinct row indices has mean $k$, for two distinct indices $k(k+2)$, and for one $k(k+2)(k+4)$. The analogous second moments are $k$ and $k(k+2)$. For $k\le N$ the denominator in the last fraction for $D_N$ is at most $12N(k+1)$. For $k\ge N$ it is at most $6(k+1)^2$. Substitution proves the asserted lower bound in both cases.
\end{proof}

Thus $D_N/\sum_i b_i$ tends to zero exactly when the fraction of $\sum_i b_i$ beyond $\lfloor\varepsilon N\rfloor$ vanishes for every fixed $\varepsilon>0$. To see sufficiency, split the sum at that index and then let $\varepsilon$ decrease to zero. Necessity follows by restricting the lower bound to the tail. Effective rank of $\Sigma$ alone can be misleading. A covariance with one eigenvalue 1 and $N^2$ further eigenvalues $1/N^2$ has trace divided by operator norm equal to 2, yet its relative loss is bounded away from zero.

\begin{corollary}[Polynomial versus exponential batches]
At standard Gaussian data the polar rule has integrated velocity loss at most $(d+1)/N$ for $N\ge d$. If $d/N\to0$ and $\log N=o(d)$ this tends to zero, whereas any rule valid up to vanishing row error over all smooth positive data densities has limiting inferior loss at least $\pi/2$.
\end{corollary}
\begin{proof}
Predict zero velocity and apply Theorem~\ref{thm:spectrum} with all $b_i=1$. In the row converse take $m=\lceil dN^2\rceil$ as before. Its logarithm is $o(d)$, so \eqref{eq:clip} holds with $A=0$, yielding $H(0)=\pi/2$. Independent pairing attains that limit by Gaussian regression.
\end{proof}

\subsection{Unknown location as well as covariance}
Suppose the rows of $Y$ are now iid $\N(\theta,\Sigma)$, with arbitrary unknown $\theta\in\mathbb R^d$ and $\Sigma\succ0$. Exact batch validity over this family forces one more restriction. Put $u=\mathbf1/\sqrt N$ and let $H$ have orthonormal rows spanning $u^\perp$. Write $A(B,C)$ for the aligned output in \eqref{eq:polar} applied to data $B$ and independent noise $C$.

\medskip\noindent\textbf{Corollary to Theorems~\ref{thm:polar} and~\ref{thm:spectrum}.}
The rule
\[
 X=uu^\top G+H^\top A(HY,HG)
\]
has iid standard Gaussian rows and simultaneously minimizes $\E\|X-Y\|_F^2$ at every parameter among all kernels valid on this full family. The minimum is
\[
 N(d+\tr\Sigma+\|\theta\|^2)-2\E\|(HY)(HG)^\top\|_* .
\]
For $N=1$ take $X=G$ and omit the last term.

\begin{proof}
In orthogonal row coordinates the data split into $w=u^\top Y\sim\N(\sqrt N\,\theta,\Sigma)$, viewed as a row, and an independent array $B=HY$ of $N-1$ centered rows. The same transformation of $G$ gives independent standard modes. By Theorem~\ref{thm:polar} the aligned contrast noise is standard Gaussian and independent of $u^\top G$. Inverting the orthogonal transformation proves validity.

The statistic $(w,B^\top B)$ is equivalent to $(w,Y^\top Y)$. Relative to standard Gaussian data the likelihood is a parameter-only factor times
\[
 \exp\{\sqrt N\,w\Sigma^{-1}\theta+\tfrac12\tr[(I-\Sigma^{-1})Y^\top Y]\}.
\]
The natural parameters contain an open neighborhood of zero in $\mathbb R^d\times\operatorname{Sym}_d$. The signed-measure Laplace argument of Theorem~\ref{thm:polar} gives completeness, including on singular supports. By sufficiency the conditional law of the output given the statistic is common to all parameters. Exact validity and completeness therefore imply that the entire output is independent of $(w,B^\top B)$. Thus $\E\langle u^\top X,w\rangle=0$, and for $C=HX$, the Gram $C^\top C$ is independent of $B^\top B$ with the law of $(HG)^\top HG$. The bound
\[
 \langle C,B\rangle_F\le
 \tr\sqrt{(C^\top C)^{1/2}(B^\top B)(C^\top C)^{1/2}}
\]
has a fixed expected right side. Alignment attains equality. At $N=1$ the statistic determines the data, so the output is independent of them.
\end{proof}

With known parameters, subtracting $\theta$ and whitening gives optimal per-row cost $\|\theta\|^2+\sum_i(b_i-1)^2$. For $N\ge2$ the excess under simultaneous validity is
\[
 2\sum_i b_i-\frac{2(N-1)}{N}P_{N-1}(b)
 =\frac2N\sum_i b_i+\frac{2(N-1)}{N}D_{N-1}(b).
\]
The first term is the price of losing alignment in the sample mean. At $\theta=0,\Sigma=I_d$ the zero predictor and Theorem~\ref{thm:spectrum} give integrated velocity risk at most $2/N+(d+1)/N=(d+3)/N$ for $N-1\ge d$. This bound stays finite at a fixed positive aspect ratio and vanishes when $d/N\to0$. The cost theorem leaves the optimal nonlinear velocity risk open.

Use a Householder reflection taking $u$ to the first basis vector. Its remaining rows give $H$, and the forward and reverse applications add $O(Nd)$ work. In 16,000 independent trials per setting at $(N,d)=(1,4),(3,5),(5,4),(9,3)$, the simulated costs agreed with the formula within $1.2$ paired standard errors. The largest observed absolute entrywise discrepancy between $X^\top X$ and $G^\top G$ was below $8\cdot10^{-14}$. These finite checks, reported in the inspection supplement, test the implementation.

\paragraph{A failure outside the model.}
For $d=1$, $N\ge2$, and iid symmetric signs $Y_i$, optimal alignment forces $X=\|G\|Y/\sqrt N$. The individual fourth moment is $1+2/N$. All rows have identical absolute value. This event has probability zero for iid standard normals, so the batch TV error is one. Preserving the Gram matrix alone supplies no distributional guarantee.

\section{Finite Gaussian experiments}\label{sec:emp}
We evaluated what changes when the sampler may use the Gaussian family assumption of Section~\ref{sec:polar}. The methods start from the same two arrays in each trial. We compared independent pairing, the globally minimum-cost permutation by linear assignment, and the polar rule. Each data row has independent coordinates. Half have standard deviation 1, the rest $s$ with $s\in\{1,2,4\}$. We used $d\in\{8,32,128\}$ and $N/d\in\{1/4,1,4,16\}$ subject to $N\le512$. There were 102,912 independent trials across 33 settings. Per setting we used 16,384, 4,096, 2,048, 1,024 or 256 trials at $N=2,8,32,128$ or $512$, respectively. Each cell has its own deterministic random stream.

\paragraph{Velocity proxy.}
We estimated integrated population error for the best time-dependent scalar coefficient in each group. At coordinate scale $v$ and correlation $\rho$ the least-squares formula integrates to
\[
 \int_0^1\frac{v^2(1-\rho^2)}
 {(1-t)^2+2v\rho t(1-t)+v^2t^2}\,dt
    =v\sqrt{1-\rho^2}\arccos(\rho).
\]
The substitution $z=vt/(1-t)$ proves the formula. We insert the pooled group correlations using known marginal variances. This measures an oracle linear predictor and bounds the population optimal risk from above when evaluated at true moments. No network was fitted. Standard errors use independent trials as units and pair methods within each trial.

\begin{table}[ht]
\centering
\caption{Paired comparisons at $d=32$ and $s=2$. The optimum with known covariance is 0.5 in cost and zero in velocity error. SE refers to the cost difference. All losses are per coordinate.}\label{tab:mix}
\medskip
\begin{tabular}{rrrrrr}
\toprule
 & \multicolumn{3}{c}{Quadratic cost}&\multicolumn{2}{c}{Linear velocity error}\\
\cmidrule(lr){2-4}\cmidrule(lr){5-6}
$N$ & Permutation & Polar & Paired SE & Permutation & Polar\\
\midrule
8  &  2.84437 & 2.22928 & 0.00188 & 1.97299 & 1.53165 \\
32  &  2.49054 & 1.22688 & 0.00132 & 1.72677 & 0.68998 \\
128  &  2.21598 & 0.68223 & 0.00091 & 1.52380 & 0.18089 \\
512  &  1.99999 & 0.54552 & 0.00085 & 1.35598 & 0.04825 \\
\bottomrule
\end{tabular}
\end{table}

Across the 22 primary settings ($s=1,2$), cost fell by 21.62--96.89\% and estimated linear error by 20.68--96.55\% relative to the best permutation. At $s=4$ these ranges were 13.34--40.83\% and 25.60--97.04\%, respectively. In Table~\ref{tab:mix} at $N=512$ the cost difference was $1.45447$ (SE $0.00085$). The independent pairing had cost $3.49797$ and linear error $2.35662$ at this setting. Orthogonal transformations contain every permutation, so the direction of the cost comparison is forced. The size of the gap and the change in the velocity proxy are empirical.

\paragraph{Checks.}
The largest relative Gram discrepancy was $3.21\times10^{-15}$. The direct and thin implementations agreed within $2.4\times10^{-14}$ in the cross-checks. Across Gaussian cells the mixed source had empirical fourth moments between 2.9704 and 3.0116. For the sign counterexample with $N=128$ across 8,192 trials, its fourth moment was $1.01110$ (SE $0.00283$), consistent with $1.015625$ and far from 3. Validity in the Gaussian experiment follows from the proof, independently of these diagnostics. Neither experiment measures generation error.

\section{Relationship to previous work and limits}

\paragraph{Coupling design.}
Multisample flow matching and minibatch optimal transport led to extensive work on how the pair law affects the velocity field \cite{pool,tong,boite,chen}. A companion manuscript \cite{batch} studies information bounds and attainability for permutations. The same sequential coupling is used for merging masked fragments in \cite{masked} and assigning a prescribed noise list in \cite{batch}. The exact branch here specializes the shared argument to a bounded cap density. We claim no independent contribution for that argument. The new question here is what remains possible if the algorithm itself generates the noise subject to universal validity. Semidiscrete plans \cite{semi,kong} work with a specified target dataset. One-sided quantile and tree methods \cite{kim,tree} construct noise from ranks or partitions, with different marginal requirements. Directional alignment \cite{wittke} and joint design of initial noise in diffusion \cite{joint} also change the coupling. These approaches motivate separating marginal from simultaneous correctness and keeping the law being optimized distinct from the family on which validity is required.

\paragraph{Distribution-free constraints.}
Completeness of order statistics and independence of ancillary statistics are classical \cite{fraser,basu,lehmann,nogales}. Multivariate ranks \cite{hallin} and perturbation-assisted synthesis \cite{pass} use related ideas. Lee \cite{retained} studies exact matching to a retained observation with two unknown discrete distributions and a hard sampling cap. The empirical maximal coupling calculation here is the known-reference counterpart of that exact argument. We make no priority claim for the exact categorical benchmark. Signed representations of exchangeable laws \cite{janson} and regularity-based extensions of Basu's theorem \cite{das} offer ways to study stability. The bounds here control rare pair events directly and allow arbitrary kernels.

\paragraph{Testing and simulation.}
The indistinguishability of samples from a distribution and from a sufficiently large random empirical measure is central to \cite{hore}. The count and selective marking arguments use this principle to control an algorithm's correlation with its own observations. Uniformity and identity tests \cite{paninski,collision,highprob} explain the square-root scale in the construction. A test lower bound alone would not constrain a rule whose output biases could cancel. Bi et al.\ \cite{bi} already test a generator's output against a posterior cell perturbation, with a target that tracks the unknown law. Here the fixed target forces a bound on the chance of selecting any observed symbol. Theorems~\ref{thm:copy} and~\ref{thm:many} combine this bound with transfer to uniform data, including when many dependent outputs may be inspected. Sampling correctors \cite{correct} alter a distribution while controlling distortion. Sample amplification \cite{amp} requires a larger batch resembling the unknown law. Private multi-sampling \cite{cheu,asoodeh} also distinguishes marginal and product accuracy and the role of dependence. Here the budget is the observed data, the reference law is fixed, and the goal is to keep a useful alignment with those particular data.

\paragraph{Gaussian geometry.}
The use of orthogonal alignment, quotient couplings \cite{orbit} and identities relating covariance distance to Procrustes cost \cite{bures,harvey} has a long history. Rotation of a structured observation also appears in equivariant flow matching \cite{klein}. Our orthogonal group instead acts on sample indices. Conditional sampling given a Gaussian Gram matrix occurs in Wishart thinning \cite{wish}. Isotropic limiting spectral calculations overlap work on fidelity of random states \cite{kudler}. Our Gaussian claims concern simultaneous statistical optimality at every covariance and a finite bound for arbitrary spectra. Quadratic cost optimality does not prove velocity optimality in this family.

\paragraph{Open questions.}
The joint bound in Section~\ref{sec:joint} sharpens Corollary~\ref{cor:accuracy} and Proposition~\ref{prop:h}. In the intermediate range a characterization by two density budgets still leaves the integrated value open, even at $R=1,\rho=0.4$. The Gaussian family transport optimum also leaves the best nonlinear velocity risk undetermined. A practically useful version needs efficient tests, robustness to misspecification, and evaluation under a fixed training budget. A smaller velocity residual need not mean a better numerical solver or a better generator. In particular the standard Gaussian design point already has identical endpoints in distribution. It isolates a statistical obstruction, and by itself supplies no evidence of improvement in image or language modeling.

\end{document}